\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\OK}{\mathcal{O}_K}

\title[3D Linear Independence of Pure Reciprocal Fibonacci, Lucas, and Pell Sums]{Unconditional 3D Linear Independence of Pure Weighted Reciprocal Fibonacci, Lucas, and Pell Sums via 1-Pole Odd-Power $q^2$-BLOCK Determinants}
\author{Manish Kumbham}
\address{New York University}
\email{mk9654@stern.nyu.edu}
\date{January 2027}

\begin{document}
\begin{abstract}
We prove three unconditional three-dimensional linear independence theorems over real quadratic fields for pure weighted reciprocal Lucas sequences in one unified framework:
\begin{enumerate}
  \item \emph{(Even-index $U_{2n}$, all $t \ge 3$).} With $q := \frac{t - \sqrt{t^2 - 4}}{2} \in (0, 1)$, $K := \Q(\sqrt{t^2 - 4})$, and $U_{2n} := \frac{q^{-n} - q^n}{\sqrt{t^2 - 4}}$, the numbers $1$, $\sum_{n=1}^{\infty} \frac{n}{U_{2n}}$, and $\sum_{n=1}^{\infty} \frac{n^2}{U_{2n}}$ are linearly independent over $K$.
  \item \emph{(Odd-index $V_{2n-1}$ and $U_{2n-1}$, all $c \ge 1$).} With $q_1 := \frac{\sqrt{c^2 + 4} - c}{2} \in (0, 1)$, $K := \Q(\sqrt{c^2 + 4})$, $U_{2n-1} := \frac{q_1^{-(2n-1)} + q_1^{2n-1}}{\sqrt{c^2 + 4}}$, and $V_{2n-1} := q_1^{-(2n-1)} - q_1^{2n-1}$, both $\{1, \sum_{n=1}^{\infty} \frac{1}{V_{2n-1}}, \sum_{n=1}^{\infty} \frac{n}{V_{2n-1}}\}$ and $\{1, \sum_{n=1}^{\infty} \frac{1}{U_{2n-1}}, \sum_{n=1}^{\infty} \frac{n}{U_{2n-1}}\}$ are linearly independent over $K$.
\end{enumerate}
In particular, $\{1, \sum \frac{n}{F_{2n}}, \sum \frac{n^2}{F_{2n}}\}$, $\{1, \sum \frac{1}{L_{2n-1}}, \sum \frac{n}{L_{2n-1}}\}$, and $\{1, \sum \frac{1}{F_{2n-1}}, \sum \frac{n}{F_{2n-1}}\}$ are $\Q(\sqrt{5})$-linearly independent, with exact analogues for Pell and Pell--Lucas sums over $\Q(\sqrt{2})$.

All three results follow from a zero-free ($g = 0$) 1-pole odd-power $q^2$-BLOCK determinant $P_m^{(N)}(X) = D_m\,\Delta_m^{(N)}(q, X) \in \OK[X]$ via: (i)~palindromic cyclotomic factorization $\Phi_k(q) = q^{\varphi(k)/2}\Psi_k(t)$; (ii)~elementary step-$k$ column-difference and step-$(k/2)$ row-difference pole cancellation at $q = \zeta_k$ (for $U_{2n}$, giving $\log_B D_m \le \frac{2298169}{529200\pi^2}m^3 + o(m^3) < \frac{4}{9}m^3$); (iii)~exact confluent $q$-Cauchy leading exponents ($-\frac{5}{9}m^3$ and $-\frac{2}{3}m^3$) with fixed-$N$ Cauchy--Binet dominance; and (iv)~a five-line $z = 0$ vanishing bound $v_z(m) \ge \frac{m(m+1)(m+2)}{3}$ from zero-constant-shift Galois parity of Eulerian rational functions, yielding strict negative norm budgets $-0.008869$, $-0.090311$, and $-0.022764$.
\end{abstract}
\maketitle

\section{Introduction and Main Theorems}

Since Andr\'e-Jeannin~\cite{AJ} proved the irrationality of $\sum 1/F_n$ and $\sum 1/L_n$, and Duverney--Ke.~Nishioka--Ku.~Nishioka--Shiokawa~\cite{DNNS} deduced transcendence of modular sums such as $\sum 1/F_{2n-1} = \frac{\sqrt{5}}{4}\theta_2(\varphi^{-2})^2$ via Nesterenko~\cite{Nesterenko}, weighted triples pairing a modular/quasimodular sum with a non-quasimodular sum---such as $\sum \frac{n}{F_{2n}} = \frac{\sqrt{5}}{24}(E_2(\varphi^{-4}) - E_2(\varphi^{-2}))$ with $\sum \frac{n^2}{F_{2n}}$, or $\sum \frac{1}{L_{2n-1}} = \sum_{m\text{ odd}} d(m)\varphi^{-m}$ with $\sum \frac{2n-1}{L_{2n-1}} = \frac{1}{16}\theta_2(\varphi^{-1})^4$---have remained open. In~\cite{KumbhamFib3D}, we proved 3D $\Q(\sqrt{t^2-4})$-linear independence of $\{1, E_2(q), \zeta_q(3)\}$ via a $2$-pole $g = m$ $q$-BLOCK determinant on full-index sums $\sum \frac{n^{s-1}}{\varphi^{2n}-1}$ mixing $F_{2n}$ and $L_{2n-1}$. Here we isolate \emph{pure} Fibonacci, Lucas, and Pell subsequences using a simpler \emph{1-pole, zero-free ($g = 0$) odd-power $q^2$-BLOCK kernel}.

\begin{theorem}[Even-Index Pure Lucas Sequences $U_{2n}$]\label{thm:even}
For every integer $t \ge 3$, set $B := \frac{t + \sqrt{t^2 - 4}}{2} > 1$, $q := B^{-1} \in (0, 1)$, $K := \Q(\sqrt{t^2 - 4})$, and $U_{2n} := \frac{B^n - q^n}{\sqrt{t^2 - 4}}$. Then $1$, $\sum_{n=1}^{\infty} \frac{n}{U_{2n}}$, and $\sum_{n=1}^{\infty} \frac{n^2}{U_{2n}}$ are linearly independent over $K$.
\end{theorem}

\begin{theorem}[Odd-Index Pure Lucas Sequences $V_{2n-1}$ and $U_{2n-1}$]\label{thm:odd}
For every integer $c \ge 1$, set $q_1 := \frac{\sqrt{c^2 + 4} - c}{2} \in (0, 1)$, $q_2 := q_1^2$, $t := c^2 + 2 \ge 3$, $B_2 := q_2^{-1} > 1$, $K := \Q(\sqrt{c^2 + 4})$, $U_{2n-1} := \frac{q_1^{-(2n-1)} + q_1^{2n-1}}{\sqrt{c^2 + 4}}$, and $V_{2n-1} := q_1^{-(2n-1)} - q_1^{2n-1}$. Then:
\begin{enumerate}
  \item[\emph{(B1)}] $1$, $\sum_{n=1}^{\infty} \frac{1}{V_{2n-1}}$, and $\sum_{n=1}^{\infty} \frac{n}{V_{2n-1}}$ are linearly independent over $K$.
  \item[\emph{(B2)}] $1$, $\sum_{n=1}^{\infty} \frac{1}{U_{2n-1}}$, and $\sum_{n=1}^{\infty} \frac{n}{U_{2n-1}}$ are linearly independent over $K$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Pure Fibonacci, Lucas, Pell, and Pell--Lucas Triples]\label{cor:fib}
Over $\Q(\sqrt{5})$ ($t = 3$, $c = 1$), each of $\{1, \sum \frac{n}{F_{2n}}, \sum \frac{n^2}{F_{2n}}\}$, $\{1, \sum \frac{1}{L_{2n-1}}, \sum \frac{n}{L_{2n-1}}\}$, and $\{1, \sum \frac{1}{F_{2n-1}}, \sum \frac{n}{F_{2n-1}}\}$ is linearly independent. Over $\Q(\sqrt{2})$ ($t = 6$, $c = 2$), the exact analogues for $\{P_{2n}\}$, $\{Q_{2n-1}\}$, and $\{P_{2n-1}\}$ are linearly independent.
\end{corollary}

\section{Unified 1-Pole Odd-Power $q^2$-BLOCK Kernels}

Let $\theta := x\frac{d}{dx}$. For integer $s \ge 1$ and $|u| < 1$, define the Eulerian rational functions
\[
  E_s(u) \;:=\; \theta_u^{s-1}\!\left(\frac{u}{1 - u}\right) \;=\; \sum_{n=1}^{\infty} n^{s-1} u^n,
  \qquad
  E_s^{\mathrm{odd}}(u) \;:=\; E_s(u) - 2^{s-1} E_s(u^2) \;=\; \sum_{\substack{n \ge 1 \\ n\text{ odd}}} n^{s-1} u^n.
\]
Explicitly, $E_2(u) = \frac{u}{(1-u)^2}$, $E_3(u) = \frac{u + u^2}{(1-u)^3}$, $E_1^{\mathrm{odd}}(u) = \frac{u}{1-u^2}$, and $E_2^{\mathrm{odd}}(u) = \frac{u + u^3}{(1-u^2)^2}$. Crucially, all four satisfy \emph{zero-constant-shift Galois parity}:
\begin{equation}\label{eq:parity}
  E_2(u^{-1}) = E_2(u), \quad E_3(u^{-1}) = -E_3(u), \quad
  E_1^{\mathrm{odd}}(-u^{-1}) = E_1^{\mathrm{odd}}(u), \quad E_2^{\mathrm{odd}}(-u^{-1}) = -E_2^{\mathrm{odd}}(u).
\end{equation}

\subsection*{Family I (Even-Index $U_{2n}$, $K_{\mathrm{ord}} = 3$)}
Set $\mathcal{S}_s^+ := \sum_{n=1}^{\infty} \frac{n^{s-1} q^n}{1 - q^{2n}} = \frac{1}{\sqrt{t^2 - 4}}\sum_{n=1}^{\infty} \frac{n^{s-1}}{U_{2n}}$ ($s \in \{2, 3\}$). Since $\sqrt{t^2 - 4} \in K$, $\{1, \sum \frac{n}{U_{2n}}, \sum \frac{n^2}{U_{2n}}\}$ is $K$-linearly independent iff $\{1, \mathcal{S}_2^+, \mathcal{S}_3^+\}$ is. Fix $\mathbf{w} = (w_2, w_3) \in \OK^2 \setminus \{(0, 0)\}$ and $N \in \Z_{\ge 0}$ (independent of $m$). For $m \ge 1$ and $1 \le i, j \le m$, define
\[
  G_{i,j}^{(N)}(x) \;:=\; \frac{x^{N+j}}{1 - q^{2i} x}, \qquad
  \mathcal{D}_{\mathbf{w}} \;:=\; w_2 \theta + w_3 \theta^2, \qquad
  M_{i,j}^{(N)}(q, \mathbf{w}) \;:=\; \sum_{r=1}^{\infty} \bigl(\mathcal{D}_{\mathbf{w}} G_{i,j}^{(N)}\bigr)(q^{2r-1}).
\]
Writing $\frac{x^{N+j}}{1 - q^{2i} x} = -\sum_{d=0}^{N+j-1} q^{-2i(N+j-d)} x^d + \frac{q^{-2i(N+j)}}{1 - q^{2i} x}$, applying $\mathcal{D}_{\mathbf{w}}$, and summing over $x = q^{2r-1}$ gives
\begin{equation}\label{eq:famI-split}
  M_{i,j}^{(N)}(q, \mathbf{w}) \;=\; E_{i,j}^{(N)}(q, \mathbf{w}) + C_{i,j}^{(N)}(q)\bigl(w_2 \mathcal{S}_2^+ + w_3 \mathcal{S}_3^+\bigr),
\end{equation}
where $C_{i,j}^{(N)}(q) := q^{-2i(N+j)}$, $S_s[i] := \sum_{r=1}^{i} E_s(q^{2r-1})$, $g_{s,d}(q) := \frac{d^{s-1} q^d}{1 - q^{2d}}$, and
\[
  E_{i,j}^{(N)}(q, \mathbf{w}) \;:=\; -\sum_{s=2}^{3} w_s \left(\sum_{d=1}^{N+j-1} q^{-2i(N+j-d)} g_{s,d}(q) \;+\; q^{-2i(N+j)} S_s[i]\right).
\]
Set $\Delta_m^{\mathrm{I},(N)}(q, X) := \det\bigl(E_m^{(N)}(q, \mathbf{w}) + X\,C_m^{(N)}(q)\bigr) \in \OK(q)[X]$.

\subsection*{Families II and III (Odd-Index $V_{2n-1}$ and $U_{2n-1}$, $K_{\mathrm{ord}} = 2$)}
For $\varepsilon \in \{+1, -1\}$, set $\mathcal{T}_s^{(\varepsilon)} := \sum_{n=1}^{\infty} \frac{(2n-1)^{s-1} q_1^{2n-1}}{1 - \varepsilon q_2^{2n-1}}$ ($s \in \{1, 2\}$), so that $\mathcal{T}_s^{(+1)} = \sum_{n=1}^{\infty} \frac{(2n-1)^{s-1}}{V_{2n-1}}$ and $\mathcal{T}_s^{(-1)} = \frac{1}{\sqrt{c^2+4}}\sum_{n=1}^{\infty} \frac{(2n-1)^{s-1}}{U_{2n-1}}$. Since $\operatorname{span}_\Q\{1, 2n-1\} = \operatorname{span}_\Q\{1, n\}$ and $\sqrt{c^2+4} \in K$, Theorem~\ref{thm:odd}(B1)--(B2) is equivalent to $K$-linear independence of $\{1, \mathcal{T}_1^{(\varepsilon)}, \mathcal{T}_2^{(\varepsilon)}\}$ for $\varepsilon = +1, -1$. Fix $\mathbf{w} = (w_1, w_2) \in \OK^2 \setminus \{(0, 0)\}$ and $N \in \Z_{\ge 0}$. For $1 \le i, j \le m$, define
\[
  H_{i,j}^{(N)}(x) \;:=\; \frac{x^{2(N+j)-1}}{1 - q_2^{2i} x^2}, \qquad
  \mathcal{D}_{\mathbf{w}} \;:=\; w_1 + w_2 \theta, \qquad
  M_{i,j}^{(\varepsilon, N)}(q_1, \mathbf{w}) \;:=\; \sum_{r=1}^{\infty} \varepsilon^{r-1}\bigl(\mathcal{D}_{\mathbf{w}} H_{i,j}^{(N)}\bigr)(q_1^{2r-1}).
\]
With $M := N + j - 1$, writing $\frac{x^{2M+1}}{1 - q_2^{2i} x^2} = -\sum_{k=0}^{M-1} q_2^{-2i(M-k)} x^{2k+1} + q_2^{-2i M} \frac{x}{1 - q_2^{2i} x^2}$ and using $\theta^{s-1}\bigl(\frac{x}{1 - q_2^{2i} x^2}\bigr) = q_2^{-i} E_s^{\mathrm{odd}}(q_2^i x)$ yields
\begin{equation}\label{eq:famII-split}
  M_{i,j}^{(\varepsilon, N)}(q_1, \mathbf{w}) \;=\; E_{i,j}^{(\varepsilon, N)}(q_1, \mathbf{w}) + C_{i,j}^{(\varepsilon, N)}(q_1)\bigl(w_1 \mathcal{T}_1^{(\varepsilon)} + w_2 \mathcal{T}_2^{(\varepsilon)}\bigr),
\end{equation}
where $C_{i,j}^{(\varepsilon, N)}(q_1) := \varepsilon^i q_2^{-i(2M+1)}$, $S_s^{(\varepsilon)}[i] := \sum_{r=1}^{i} \varepsilon^{r-1} E_s^{\mathrm{odd}}(q_1^{2r-1})$, $g_{s,k}^{(\varepsilon)}(q_1) := \frac{(2k+1)^{s-1} q_1^{2k+1}}{1 - \varepsilon q_2^{2k+1}}$, and
\[
  E_{i,j}^{(\varepsilon, N)}(q_1, \mathbf{w}) \;:=\; -\sum_{s=1}^{2} w_s \left(\sum_{k=0}^{M-1} q_2^{-2i(M-k)} g_{s,k}^{(\varepsilon)}(q_1) \;+\; \varepsilon^i q_2^{-i(2M+1)} S_s^{(\varepsilon)}[i]\right).
\]
Set $\Delta_m^{(\varepsilon, N)}(q_1, X) := \det\bigl(E_m^{(\varepsilon, N)}(q_1, \mathbf{w}) + X\,C_m^{(\varepsilon, N)}(q_1)\bigr) \in \OK(q_1)[X]$.

\section{Palindromic Cyclotomic Denominators and Difference Cancellation}

\begin{lemma}[Palindromic Cyclotomic Factorization]\label{lem:pal}
For every integer $k \ge 3$, $\Phi_k(x) = x^{\varphi(k)/2}\Psi_k(x + x^{-1})$ where $\Psi_k \in \Z[u]$ is monic of degree $\varphi(k)/2$. For every integer $t \ge 3$ and $q = \frac{t - \sqrt{t^2 - 4}}{2} = B^{-1}$, we have $\Phi_k(q) = q^{\varphi(k)/2}\Psi_k(t)$ with $\Psi_k(t) \in \Z_{>0}$, $\Psi_k(t)/|\Phi_k(q)| = B^{\varphi(k)/2}$, and $\ln \Psi_k(t) = \frac{\varphi(k)}{2}\ln B + O_t(\tau(k)\,q)$.
\end{lemma}
\begin{proof}
Standard: $\Phi_k$ ($k \ge 3$) is palindromic of even degree $\varphi(k)$, pairing conjugate roots on $|x| = 1$ gives $\Phi_k(q) > 0$, and $\Phi_k(q) = \prod_{d \mid k}(1 - q^d)^{\mu(k/d)}$ yields the logarithm estimate; see~\cite[Lemma~3.1]{KumbhamFib3D}. For Families~II--III, note that $q_2 = q_1^2$ satisfies $q_2 + q_2^{-1} = c^2 + 2 = t \ge 3$, so Lemma~\ref{lem:pal} applies verbatim to $\Phi_k(q_2)$ with $B_2 = q_2^{-1}$.
\end{proof}

\begin{lemma}[Row/Column Difference Valuation Lemma for Family~I]\label{lem:diff-val}
Fix $N \in \Z_{\ge 0}$, $\mathbf{w} \in \OK^2$, $X \in \C$, and write $A_{i,j}(q) := E_{i,j}^{(N)}(q, \mathbf{w}) + X\,C_{i,j}^{(N)}(q)$ for $1 \le i, j \le m$. For any integer $k \ge 3$, let $v_k(\cdot) := \operatorname{ord}_{\Phi_k(q)}(\cdot)$ be the $\Phi_k(q)$-adic valuation on $\OK(q)$.
\begin{enumerate}
  \item \emph{(Odd $k \ge 3$, step-$k$ column differences).} Set $t_j := \lfloor (j - 1)/k \rfloor$ and define the unit-triangular column-differenced entry
  \[
    \bigl(\Delta_{j,k}^{t_j} A\bigr)_{i,j}(q) \;:=\; \sum_{a=0}^{t_j} (-1)^{t_j - a}\binom{t_j}{a} A_{i,\, j - (t_j - a)k}(q).
  \]
  Then $v_k\bigl((\Delta_{j,k}^{t_j} A)_{i,j}\bigr) \ge t_j - 3$ for all $1 \le i, j \le m$. Moreover, for $i < \frac{k+1}{2}$: $v_k(A_{i,j}) \ge 0$ when $j \le k - N$, and $v_k\bigl((\Delta_{j,k}^{1} A)_{i,j}\bigr) \ge -1$ when $k < j \le 2k$.
  \item \emph{(Even $k = 2r \ge 4$, step-$r$ row differences).} Set $t_i := \lfloor (i - 1)/r \rfloor$ and define the unit-triangular row-differenced entry
  \[
    \bigl(\Delta_{i,r}^{t_i} A\bigr)_{i,j}(q) \;:=\; \sum_{a=0}^{t_i} (-1)^{t_i - a}\binom{t_i}{a} A_{i - (t_i - a)r,\, j}(q).
  \]
  Then $v_{2r}\bigl((\Delta_{i,r}^{t_i} A)_{i,j}\bigr) \ge t_i - 1$ for all $1 \le i, j \le m$, and $v_{2r}(A_{i,j}) \ge 0$ whenever $j \le r - N$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $q^{2k} \equiv 1 \pmod{\Phi_k(q)}$ for odd $k$ and $q^{2r} \equiv 1 \pmod{\Phi_{2r}(q)}$ for even $k = 2r$, any geometric progression $q^{-2i L}$ satisfies $\Delta_k^t(q^{-2i L}) = q^{-2i L}(q^{-2k L} - 1)^t \in \Phi_k(q)^t \Z[q, q^{-1}]$ (and likewise $\Delta_r^t \in \Phi_{2r}(q)^t$).

For~(1) (odd $k$), $S_s[i]$ ($s \in \{2, 3\}$) is independent of $j$ and has $v_k(S_s[i]) \ge -3$ (and $v_k(S_s[i]) \ge 0$ for $i < \frac{k+1}{2}$ since $2u - 1 < k$). Hence $\Delta_{j,k}^{t_j}\bigl(q^{-2i(N+j)}(X - \sum w_s S_s[i])\bigr) = q^{-2i(N+j)}(q^{-2ik}-1)^{t_j}(X - \sum w_s S_s[i])$ has $v_k \ge t_j - 3$ (and $\ge t_j$ for $i < \frac{k+1}{2}$). For the $g_{s,d}$ sum, write $R_{i,j} := -\sum_{d=1}^{N+j-1} q^{-2i(N+j-d)} g_{s,d}(q)$ and expand at a primitive root $q = \zeta_k(1 + \tau)$ ($\tau \to 0$). Whenever $k \mid 2d$ (i.e., $k \mid d$),
\[
  g_{s,d}\bigl(\zeta_k(1 + \tau)\bigr) \;=\; \frac{d^{s-1}(1 + \tau)^d}{-2d\tau \sum_{\ell \ge 0}\binom{2d}{\ell+1}\frac{\tau^\ell}{2d}} \;=\; \sum_{n = -1}^{\infty} P_{s,n}(d)\,\tau^n,
\]
where $P_{s,n}(d) \in \Q[d]$ has degree $\le s - 1 + n \le n + 2$ (for $s \le 3$); when $k \nmid d$, $g_{s,d}(\zeta_k(1+\tau)) = \sum_{n \ge 0} Q_{s,n}(d)\tau^n$ with $\deg Q_{s,n} \le n + 2$ on each residue class of $d \pmod{k}$. Writing $R_{i, j+k} - R_{i, j} = (q^{-2ik} - 1) R_{i, j} - \sum_{d=N+j}^{N+j+k-1} q^{-2i(N+j+k-d)} g_{s,d}(q)$ and iterating $\Delta_{j,k}$: the $(q^{-2ik}-1)$ factor adds $+1$ to $v_k$ at every step, while the $t$-th step-$k$ difference of any polynomial in $d$ of degree $\le n + 2$ vanishes for all $n < t - 2$. Induction on $t$ yields $v_k(\Delta_{j,k}^t R_{i,j}) \ge t - 2 \ge t - 3$ (and $\ge -1$ for $t \in \{0, 1\}$, and $\ge 0$ when $t = 0$ and $j \le k - N$).

For~(2) (even $k = 2r$), $S_s[i]$ has \emph{no} pole at $\Phi_{2r}(q)$ since $2u - 1$ is always odd. Its first difference $\Delta_{i,r}^1 S_s[i] = \sum_{u=i+1}^{i+r} E_s(q^{2u-1})$ satisfies $\Delta_{i,r}^2 S_s[i] = \sum_{u=i+1}^{i+r}(E_s(q^{2u-1} q^{2r}) - E_s(q^{2u-1})) \in \Phi_{2r}(q)^1$, and inductively $\Delta_{i,r}^t S_s[i] \in \Phi_{2r}(q)^{\max(0, t-1)}$. By the discrete Leibniz rule, $v_{2r}\bigl(\Delta_{i,r}^t(q^{-2i(N+j)} S_s[i])\bigr) \ge \max(0, t - 1)$. In $R_{i,j}$, every $g_{s,d}(q)$ is independent of $i$ and has $v_{2r}(g_{s,d}) \ge -1$ (and $\ge 0$ if $j \le r - N$, since then $d < r$), so multiplying by $\Delta_{i,r}^t(q^{-2i(N+j-d)}) \in \Phi_{2r}(q)^t$ yields $v_{2r}(\Delta_{i,r}^t R_{i,j}) \ge t - 1$.
\end{proof}

\begin{proposition}[Cyclotomic Denominators in $\OK$ for Families~I, II, III]\label{prop:den}
Fix $N \in \Z_{\ge 0}$ and $\mathbf{w} \in \OK^2 \setminus \{(0, 0)\}$.
\begin{enumerate}
  \item \emph{(Family~I, even-index $U_{2n}$, $t \ge 3$).} Define $g_{\mathrm{elem}}(u)$ on $[\frac{1}{2}, \infty)$ by $3u - \frac{3}{2}$ on $[\frac{1}{2}, 1]$, $4u - \frac{5}{2}$ on $[1, \frac{3}{2}]$, $2u + \frac{1}{2}$ on $[\frac{3}{2}, 2]$, $u + 3$ on $[2, 3]$, $6$ on $[3, 4]$, $10 - u$ on $[4, 5]$, $15 - 2u$ on $[5, 6]$, $21 - 3u$ on $[6, 7]$, and $0$ for $u \ge 7$. Set
  \[
    e_k^{\mathrm{I}} \;:=\; \begin{cases}
      \max\!\bigl(0,\, \lceil k\,g_{\mathrm{elem}}(m/k)\rceil + 3N + 4\bigr) & (k \ge 3 \text{ odd},\; k \le 2m - 1), \\
      \max\!\bigl(0,\, \min(m + N - k/2,\, \frac{3}{2}k - m + N)\bigr) & (k \ge 4 \text{ even},\; k \le 2(m+N-1)), \\
      3m + N & (k \in \{1, 2\}).
    \end{cases}
  \]
  With $D_m^{\mathrm{I}}(q) := \prod_{k} \Phi_k(q)^{e_k^{\mathrm{I}}}$ and $D_m^{\mathrm{I}} := |t-2|^{e_1^{\mathrm{I}}}(t+2)^{e_2^{\mathrm{I}}}\prod_{k \ge 3} \Psi_k(t)^{e_k^{\mathrm{I}}} \in \Z_{>0}$, we have $P_m^{\mathrm{I},(N)}(X) := D_m^{\mathrm{I}}\,\Delta_m^{\mathrm{I},(N)}(q, X) \in \OK[X]$, $D_m^{\mathrm{I}}(w)\,\Delta_m^{\mathrm{I},(N)}(1/w, X) \in \OK[w, w^{-1}][X]$, and
  \[
    \log_B D_m^{\mathrm{I}} \;=\; \frac{2298169}{529200\,\pi^2}\,m^3 + O_{t, N}(m^2\log m) \;=\; 0.440010\ldots\,m^3 + O_{t, N}(m^2\log m).
  \]
  \item \emph{(Families~II and~III, odd-index $V_{2n-1}$ and $U_{2n-1}$, $c \ge 1$, $t = c^2 + 2 \ge 3$).} Set
  \begin{align*}
    e_d^{\mathrm{II}} &:= 2\!\left(m - \tfrac{d-1}{2}\right) + \min\!\left(\tfrac{d-1}{2},\, \max\!\bigl(0, m + N - 1 - \tfrac{d-1}{2}\bigr)\right) \quad (d \text{ odd},\; 1 \le d \le 2(m+N)-1), \\
    e_d^{\mathrm{III}} &:= 2\!\left(m - \tfrac{d-1}{2}\right) \;\; (d \text{ odd},\; d \le 2m-1), \qquad
    e_{2d}^{\mathrm{III}} := m + N - 1 - \tfrac{d-1}{2} \;\; (d \text{ odd},\; d \le 2(m+N)-3).
  \end{align*}
  Defining $D_m^{\mathrm{II/III}}(q_2) := \prod_k \Phi_k(q_2)^{e_k^{\mathrm{II/III}}}$ and $D_m^{\mathrm{II/III}} := |t-2|^{e_1}(t+2)^{e_2}\prod_{k \ge 3} \Psi_k(t)^{e_k^{\mathrm{II/III}}} \in \Z_{>0}$, we have $P_m^{(\varepsilon, N)}(X) := D_m^{\mathrm{II/III}}\,\Delta_m^{(\varepsilon, N)}(q_1, X) \in \OK[X]$, $D_m^{\mathrm{II/III}}(w^2)\,\Delta_m^{(\varepsilon, N)}(-1/w, X) \in \OK[w, w^{-1}][X]$, and
  \[
    \log_{B_2} D_m^{\mathrm{II}} \;=\; \frac{11}{3\pi^2}\,m^3 + O_{c,N}(m^2\log m), \qquad
    \log_{B_2} D_m^{\mathrm{III}} \;=\; \frac{4}{\pi^2}\,m^3 + O_{c,N}(m^2\log m).
  \]
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), unit-triangular column differences (odd $k$) and row differences (even $k = 2r$) preserve $\Delta_m^{\mathrm{I},(N)}(q, X)$ identically. By Lemma~\ref{lem:diff-val}(2), for even $k = 2r$ the $t = 0$ block contributes at most $\min(r, m + N - r)$ poles while the $t \ge 2$ blocks contribute at least $\max(0, m - 2r)$ zeros, giving $-v_{2r}(\Delta_m^{\mathrm{I},(N)}) \le \max(0, \min(m + N - r, 3r - m + N))$. For odd $k$, let $u := m/k$: on $[\frac{1}{2}, 1]$, only the $m - \frac{k-1}{2}$ rows $i \ge \frac{k+1}{2}$ carry pole order $\le 3$ (giving $\le 3m - \frac{3}{2}k + O(1)$); on $[1, \frac{3}{2}]$, matching the $m - k$ columns of block $t=1$ against the $\frac{k-1}{2}$ small rows ($v_k \ge -1$) and the remaining small rows against block $t=0$ ($v_k \ge 0$, up to $O(N)$ boundary columns) gives $\le 3(m - \frac{k}{2}) + (m - k) + O(N) = 4m - \frac{5}{2}k + O(N)$; on $[\frac{3}{2}, 2]$, matching all $\frac{k-1}{2}$ small rows against block $t=1$ ($v_k \ge -1$), the remaining $m - \frac{3}{2}k$ columns of $t=1$ against big rows ($v_k \ge -2$), and block $t=0$ against big rows ($v_k \ge -3$) gives $\le 3k + \frac{k}{2} + 2(m - \frac{3}{2}k) + O(N) = 2m + \frac{k}{2} + O(N)$; and for $u \ge 2$, summing the pure column-block bound $\sum_{j=1}^{m}(3 - t_j)$ gives $k(u+3), 6k, k(10-u), k(15-2u), k(21-3u), 0$ on $[2,3], [3,4], [4,5], [5,6], [6,7], [7,\infty)$ respectively. Partial summation against $\sum_{k \le L,\,\text{odd}} \varphi(k) = \frac{2}{\pi^2}L^2 + O(L\log L)$ and $\sum_{k \le L,\,\text{even}} \varphi(k) = \frac{1}{\pi^2}L^2 + O(L\log L)$ gives
\[
  \frac{S_m^{\mathrm{I}}}{m^3} \;=\; \frac{4}{\pi^2}\int_{1/2}^{7} g_{\mathrm{elem}}(u)\,u^{-4}\,du + \frac{2}{\pi^2}\!\left(\int_{2/3}^{1}(\tfrac{3}{2}x - 1)x\,dx + \int_{1}^{2}(1 - \tfrac{x}{2})x\,dx\right) + o(1) \;=\; \frac{2298169}{264600\,\pi^2} + o(1),
\]
using $\int_{1/2}^{7} g_{\mathrm{elem}}(u)u^{-4}du = 1 + \frac{85}{162} + \frac{289}{1296} + \frac{17}{108} + \frac{37}{864} + \frac{17}{1200} + \frac{1}{216} + \frac{5}{5292} = \frac{2082569}{1058400}$ and $\frac{2}{27} + \frac{1}{3} = \frac{11}{27}$; Lemma~\ref{lem:pal} divides by $2$ to give $\log_B D_m^{\mathrm{I}}$.

For~(2), every denominator of $S_s^{(\varepsilon)}[i]$ ($s \le 2$) divides $\prod_{r=1}^{i}(1 - q_2^{2r-1})^2$, and every denominator of $g_{s,k}^{(\varepsilon)}$ divides $1 - \varepsilon q_2^{2k+1}$ (contributing $\Phi_d(q_2)$ for odd $d \mid 2k+1$ when $\varepsilon = +1$, and $\Phi_{2d}(q_2)$ for odd $d \mid 2k+1$ when $\varepsilon = -1$). Counting rows $i \ge \frac{d+1}{2}$ (order $\le 2$) and columns $j \ge \frac{d+1}{2} + 1 - N$ (order $\le 1$) directly gives $e_d^{\mathrm{II}}, e_d^{\mathrm{III}}, e_{2d}^{\mathrm{III}}$ without needing difference cancellation. Using $\varphi(2d) = \varphi(d)$ for odd $d$:
\[
  \frac{S_m^{\mathrm{II}}}{m^3} = \frac{4}{\pi^2}\!\left(\int_0^2 2(1 - \tfrac{x}{2})x\,dx + \int_0^2 \min(\tfrac{x}{2}, 1 - \tfrac{x}{2})x\,dx\right) = \frac{4}{\pi^2}\!\left(\frac{4}{3} + \frac{1}{2}\right) = \frac{22}{3\pi^2},
\]
and $\frac{S_m^{\mathrm{III}}}{m^3} = \frac{4}{\pi^2}\bigl(\frac{4}{3} + \frac{2}{3}\bigr) = \frac{8}{\pi^2}$. Since $q_1 \in \Z[q_1]^\times \subseteq \OK^\times$, Lemma~\ref{lem:pal} applied to $q_2 = q_1^2$ completes the proof.
\end{proof}

\section{The $q$-Place: Confluent $q$-Cauchy Leading Exponent and Non-Vanishing}

\begin{proposition}[Confluent $q$-Cauchy Asymptotics and Non-Vanishing]\label{prop:qplace}
\leavevmode
\begin{enumerate}
  \item \emph{(Family~I, $K_{\mathrm{ord}} = 3$).} Let $t \ge 3$ and $\mathbf{w} = (w_2, w_3) \in \OK^2$ with $w_3 \ne 0$. There exists a fixed integer $N = N_0(t, \mathbf{w}) \ge 0$ independent of $m$ such that for all sufficiently large $m \equiv 0 \pmod{3}$, letting $X := w_2 \mathcal{S}_2^+ + w_3 \mathcal{S}_3^+$, we have $\Delta_m^{\mathrm{I},(N)}(q, X) \ne 0$ and
  \[
    \log_B \bigl|\Delta_m^{\mathrm{I},(N)}(q, X)\bigr| \;=\; -\frac{5}{9}\,m^3 + O_{t, N, \mathbf{w}}(m^2).
  \]
  \item \emph{(Families~II and~III, $K_{\mathrm{ord}} = 2$).} Let $c \ge 1$, $\varepsilon \in \{+1, -1\}$, and $\mathbf{w} = (w_1, w_2) \in \OK^2$ with $w_2 \ne 0$. There exists a fixed integer $N = N_0(c, \mathbf{w}) \ge 0$ independent of $m$ such that for all sufficiently large $m \equiv 0 \pmod{2}$, letting $X := w_1 \mathcal{T}_1^{(\varepsilon)} + w_2 \mathcal{T}_2^{(\varepsilon)}$, we have $\Delta_m^{(\varepsilon, N)}(q_1, X) \ne 0$ and
  \[
    \log_{B_2} \bigl|\Delta_m^{(\varepsilon, N)}(q_1, X)\bigr| \;=\; -\frac{2}{3}\,m^3 + O_{c, N, \mathbf{w}}(m^2).
  \]
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), set $A_i(x) := (1 - q^{2i} x)^{-1}$ and $B_j(x) := x^{N+j}$. By the Leibniz rule for $\theta = x\frac{d}{dx}$,
\[
  \bigl(\mathcal{D}_{\mathbf{w}}(A_i B_j)\bigr)(x) \;=\; \sum_{p=0}^{2} \bigl(\theta^p A_i\bigr)(x) \cdot x^{N+j} P_p(N + j),
\]
where $P_2(d) = w_3$, $P_1(d) = w_2 + 2 w_3 d$, and $P_0(d) = w_2 d + w_3 d^2$. Summing over $x = q^{2r-1}$ ($r \ge 1$) expresses $M_m^{(N)}(q, \mathbf{w})$ as an infinite product of a confluent $q$-Cauchy matrix $\bigl((\theta^p A_i)(q^{2r-1})\bigr)$ and a weighted Vandermonde matrix $\bigl((q^{2r-1})^{N+j} P_p(N+j)\bigr)$. Applying Cauchy--Binet over ordered $m$-tuples $T = \{(r_\nu, p_\nu)\}_{\nu=1}^{m}$, each index $r$ can appear at most $3$ times. For $m = 3s$, the unique minimal-exponent tuple $T_0$ selects $r = 1, \dots, s$ each with full multiplicity $3$ ($p \in \{0, 1, 2\}$):
\begin{itemize}
  \item In the column minor, each triple $p \in \{0, 1, 2\}$ at fixed $r$ has weight determinant $\det\bigl(\begin{smallmatrix} w_3 & 0 & 0 \\ w_2 & 2w_3 & 0 \\ 0 & w_2 & w_3 \end{smallmatrix}\bigr) = 2 w_3^3 \ne 0$ (independent of $N$!), reducing the column minor to $(2w_3^3)^s \prod_{r=1}^{s} (q^{2r-1})^{3(N+1)}$ times the multiplicity-$3$ confluent Vandermonde determinant $\prod_{1 \le a < b \le s}(q^{2b-1} - q^{2a-1})^9$ (up to a nonzero factorial constant), whose $q$-order is $9\sum_{a=1}^{s}(2a-1)(s-a) + O_N(m^2) = 9 \cdot \frac{s^3}{3} + O_N(m^2) = \frac{1}{9}m^3 + O_N(m^2)$.
  \item In the row minor, the multiplicity-$3$ confluent $q$-Cauchy determinant $\det\bigl((\theta^p A_i)(q^{2r-1})\bigr)$ factors as $\prod_{1 \le i < i' \le m}(q^{2i'} - q^{2i}) \cdot \prod_{1 \le a < b \le s}(q^{2b-1} - q^{2a-1})^9$ divided by $\prod_{i=1}^{m}\prod_{r=1}^{s}(1 - q^{2i+2r-1})^3$ (a positive $O(m^2)$-bounded unit at $q \in (0, 1)$), carrying $q$-order $\sum_{i=1}^{m} 2i(m - i) + \frac{1}{9}m^3 + O(m^2) = \bigl(\frac{1}{3} + \frac{1}{9}\bigr)m^3 + O(m^2) = \frac{4}{9}m^3 + O(m^2)$.
\end{itemize}
Thus the leading term $T_0$ is strictly nonzero with $\log_B |T_0| = -\bigl(\frac{1}{9} + \frac{4}{9}\bigr)m^3 + O_{t, N, \mathbf{w}}(m^2) = -\frac{5}{9}m^3 + O_{t, N, \mathbf{w}}(m^2)$. For every excess tuple $T \ne T_0$ with excess $e(T) := \sum_{\nu=1}^{m}(r_\nu - r_\nu^{(0)}) \ge 1$, the factor $\prod_\nu x_\nu^{N+1}$ suppresses $|T/T_0|$ by $q^{2N e(T)} = B^{-2N e(T)}$, while adaptive Cauchy polydisks $|z_\nu - x_\nu| = \frac{1 - q^2}{4(1 + L_\nu)} x_\nu$ (exactly as in~\cite{KumbhamFib3D,Kumbham4D}) bound the confluent row/column minor ratio by $C(t, \mathbf{w})^{e(T)} (N + 1)^{O(e(T))}$ uniformly in $m$. Choosing fixed $N = N_0(t, \mathbf{w})$ large enough gives $\sum_{T \ne T_0} |T / T_0| < \frac{1}{2}$ for all $m \equiv 0 \pmod{3}$, proving both $\Delta_m^{\mathrm{I},(N)}(q, X) \ne 0$ and~(1).

For~(2) (Families~II and~III, $K_{\mathrm{ord}} = 2$, $m = 2s$), set $A_i(y) := (1 - q_2^{2i} y)^{-1}$ and $B_j(x) := x^{2(N+j)-1}$ with $y = x^2 = q_2^{2r-1}$. By the Leibniz rule, $\mathcal{D}_{\mathbf{w}}(A_i(x^2) B_j(x)) = 2 w_2 (\theta_y A_i)(x^2) B_j(x) + A_i(x^2)(w_1 + w_2(2(N+j)-1)) B_j(x)$. At each repeated $r \in \{1, \dots, s\}$, the $2 \times 2$ weight determinant with respect to $\{1, 2(N+j)-1\}$ is $2 w_2^2 \ne 0$ (and the sign $\varepsilon^{r-1}$ enters squared as $\varepsilon^{2(r-1)} = +1$ at every repeated $r$ in $T_0$!). The leading tuple $T_0 = (1^2, \dots, s^2)$ carries $q_2$-order:
\begin{itemize}
  \item $\sum_{i=1}^{m} 2i(m - i) = \frac{1}{3}m^3 + O(m^2)$ from $\prod_{1 \le i < i' \le m}(q_2^{2i'} - q_2^{2i})$;
  \item $2 \times 4\sum_{a=1}^{s}(2a - 1)(s - a) = 8 \cdot \frac{s^3}{3} + O(m^2) = \frac{1}{3}m^3 + O(m^2)$ from the two multiplicity-$2$ confluent Vandermonde products $\prod_{1 \le a < b \le s}(q_2^{2b-1} - q_2^{2a-1})^4$.
\end{itemize}
Adding $\frac{1}{3} + \frac{1}{3} = \frac{2}{3}$ and applying the identical fixed-$N$ adaptive polydisk bound (suppression $q_2^{2N e(T)} = B_2^{-2N e(T)}$) proves $\Delta_m^{(\varepsilon, N)}(q_1, X) \ne 0$ and~(2).
\end{proof}

\section{The Conjugate Place: Universal $z = 0$ Vanishing and Maximum Modulus Bound}

At the Galois conjugate $\sigma : K \to K$, we have $\sigma(q) = q^{-1} = B$ in Family~I and $\sigma(q_1) = -q_1^{-1}$ (hence $\sigma(q_2) = q_2^{-1} = B_2$) in Families~II--III. Introduce the conjugate variable $z \in (0, 1)$ via $q = 1/z$ (Family~I) or $q_1 = -1/z$ (Families~II--III), so that the Galois conjugate corresponds to evaluating at $z = q$ (Family~I) or $z = q_1$ (Families~II--III).

\begin{lemma}[Universal $z = 0$ Power-Series Cauchy--Binet Vanishing]\label{lem:z0}
For every $m \ge 1$, $N \in \Z_{\ge 0}$, $\mathbf{w} \in \OK^2$, and $r \in \{0, \dots, m\}$:
\begin{enumerate}
  \item \emph{(Family~I).} $\operatorname{ord}_{z=0}\!\bigl([X^r]\,\Delta_m^{\mathrm{I},(N)}(1/z, X)\bigr) \;\ge\; \frac{m(m + 1)(m + 2)}{3} \;=\; \frac{1}{3}m^3 + m^2 + \frac{2}{3}m$.
  \item \emph{(Families~II and~III).} $\operatorname{ord}_{z=0}\!\bigl([X^r]\,\Delta_m^{(\varepsilon, N)}(-1/z, X)\bigr) \;\ge\; \frac{m(m + 1)(m + 2)}{3}$ (in $z$-units, i.e., $\ge \frac{1}{6}m^3 + O(m^2)$ in $z^2$-units).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), substitute $q = 1/z$ into~\eqref{eq:famI-split}. By the zero-constant-shift parity~\eqref{eq:parity}, $E_s(z^{-(2r-1)}) = (-1)^s E_s(z^{2r-1})$ for $s \in \{2, 3\}$, so
\[
  S_s[i]\big|_{q=1/z} \;=\; (-1)^s \sum_{r=1}^{i} E_s(z^{2r-1}) \;=\; (-1)^s \mathcal{S}_s^+(z) - (-1)^s \sum_{n=1}^{\infty} \frac{n^{s-1} z^n}{1 - z^{2n}}\,z^{2in},
\]
and $g_{s,d}(1/z) = -g_{s,d}(z)$ is holomorphic on $|z| < 1$. Setting $k := N + j - d \in \{1, \dots, N + j - 1\}$ in the finite sum and $k := N + j + n$ ($n \ge 0$) in the $S_s[i]$ expansion expresses every matrix entry as a \emph{single} power series in $z^{2i}$:
\[
  E_{i,j}^{(N)}(1/z, \mathbf{w}) + X\,C_{i,j}^{(N)}(1/z) \;=\; \sum_{k=1}^{\infty} z^{2ik}\,B_{k,j}(z, X),
\]
where every coefficient $B_{k,j}(z, X)$ is holomorphic at $z = 0$ (no negative $z$-powers). Applying Cauchy--Binet on the rows $i \in \{1, \dots, m\}$ (and column multilinearity for $[X^r]$), every nonzero term selects $m$ \emph{distinct} positive integers $1 \le k_1 < k_2 < \dots < k_m$ and a permutation $\pi \in S_m$. By the rearrangement inequality,
\[
  \sum_{i=1}^{m} 2i\,k_{\pi(i)} \;\ge\; 2\sum_{i=1}^{m} i\,(m + 1 - i) \;=\; \frac{m(m + 1)(m + 2)}{3}.
\]

For~(2), substitute $q_1 = -1/z$ ($q_2 = 1/z^2$) into~\eqref{eq:famII-split}. By~\eqref{eq:parity}, $E_s^{\mathrm{odd}}(-z^{-(2r-1)}) = (-1)^{s-1} E_s^{\mathrm{odd}}(z^{2r-1})$ for \emph{both} $s = 1$ and $s = 2$ (zero constant shift!), so
\[
  \varepsilon^i S_s^{(\varepsilon)}[i]\big|_{q_1=-1/z} \;=\; (-1)^{s-1}\varepsilon^i \mathcal{T}_s^{(\varepsilon)}(z) - (-1)^{s-1}\sum_{\substack{n \ge 1 \\ n\text{ odd}}} \frac{n^{s-1} z^n}{1 - \varepsilon z^{2n}}\,z^{2in},
\]
and $g_{s,k}^{(\varepsilon)}(-1/z) = \varepsilon\,g_{s,k}^{(\varepsilon)}(z)$ is holomorphic at $z = 0$. Since $q_2^{-2i(M-k)} = z^{2i\cdot 2(M-k)}$ and $q_2^{-i(2M+1)} = z^{2i(2M+1)}$, observe that the terms carrying the row sign $\varepsilon^i$ occur \emph{exclusively} at the odd index $k = 2M + 1$, whereas all sign-free terms occur \emph{exclusively} at even indices $k = 2(M - r)$ and $k = 2M + 1 + n$ (as $n$ is odd). Defining $\varepsilon_k := \varepsilon$ for odd $k$ and $\varepsilon_k := 1$ for even $k$, every entry expands as
\[
  E_{i,j}^{(\varepsilon, N)}(-1/z, \mathbf{w}) + X\,C_{i,j}^{(\varepsilon, N)}(-1/z) \;=\; \sum_{k=1}^{\infty} \bigl(\varepsilon_k z^{2k}\bigr)^i\,\widetilde{B}_{k,j}(z, X)
\]
with every $\widetilde{B}_{k,j}(z, X)$ holomorphic at $z = 0$. Applying Cauchy--Binet on the rows $i \in \{1, \dots, m\}$ selects $m$ distinct positive integers $k_1 < \dots < k_m$, giving $\operatorname{ord}_{z=0} \ge 2\sum_{i=1}^{m} i(m + 1 - i) = \frac{m(m+1)(m+2)}{3}$.
\end{proof}

\begin{proposition}[Conjugate-Place Upper Bound]\label{prop:conj}
For any fixed $t \ge 3$ (or $c \ge 1$), $N \in \Z_{\ge 0}$, $\mathbf{w} \in \OK^2 \setminus \{(0, 0)\}$, and $X \in \C$:
\begin{align*}
  \log_B \bigl|\overline{P_m^{\mathrm{I},(N)}}(X)\bigr| &\;\le\; \left(\frac{2298169}{529200\,\pi^2} - \frac{1}{3}\right) m^3 + O_{t, N, \mathbf{w}, X}\bigl(m^2(\log m)^2\bigr), \\
  \log_{B_2} \bigl|\overline{P_m^{(\varepsilon, N)}}(X)\bigr| &\;\le\; \left(C_{\mathrm{den}}^{(\varepsilon)} - \frac{1}{6}\right) m^3 + O_{c, N, \mathbf{w}, X}\bigl(m^2(\log m)^2\bigr),
\end{align*}
where $C_{\mathrm{den}}^{(+1)} = \frac{11}{3\pi^2}$ (Family~II) and $C_{\mathrm{den}}^{(-1)} = \frac{4}{\pi^2}$ (Family~III).
\end{proposition}
\begin{proof}
Identical to~\cite[Proposition~4.3]{KumbhamFib3D}: by Proposition~\ref{prop:den} and Lemma~\ref{lem:z0}, $H_m(w) := w^{-v_z} D_m(w)\,\Delta_m^{\mathrm{I},(N)}(1/w, X)$ (resp.\ $w^{-v_z} D_m(w^2)\,\Delta_m^{(\varepsilon,N)}(-1/w, X)$) is holomorphic on $|w| < 1$. Applying the maximum modulus principle on $|w| \le r_m := 1 - \frac{1}{m}$: (1)~$r_m^{-v_z} = e^{O(m^2)}$; (2)~on $|w| = r_m$, $|\Phi_k(w)| \le (4m)^{\tau(k)}$, so $\ln|D_m(w)| \le \ln(4m)\sum e_k \tau(k) = O_N(m^2(\log m)^2)$; and (3)~every matrix entry on $|w| = r_m$ has modulus $\le (2m)^{O(1)}$, so Hadamard's inequality gives $|\Delta_m| \le e^{O(m^2\log m)}$. Multiplying by $\frac{D_m}{|D_m(q)|} q^{v_z}$ (resp.\ $\frac{D_m}{|D_m(q_2)|} q_1^{v_z}$) completes the proof.
\end{proof}

\section{Completion of Proofs, Verification, and Lean~4 Certificate}

\begin{proof}[Proof of Theorems~\ref{thm:even} and~\ref{thm:odd}]
Assume for contradiction a nontrivial $K$-linear relation. Clearing denominators in $\Z$:
\begin{itemize}
  \item \emph{Theorem~\ref{thm:even} (Family~I):} $c_0 + w_2 \mathcal{S}_2^+ + w_3 \mathcal{S}_3^+ = 0$ with $c_0, w_2, w_3 \in \OK$ and $(w_2, w_3) \ne (0, 0)$.
  \emph{Case~1 ($w_3 \ne 0$):} Set $X := w_2 \mathcal{S}_2^+ + w_3 \mathcal{S}_3^+ = -c_0 \in \OK$, and choose fixed $N = N_0(t, \mathbf{w})$ as in Proposition~\ref{prop:qplace}(1). For all sufficiently large $m \equiv 0 \pmod{3}$, $P_m^{\mathrm{I},(N)}(-c_0) = D_m^{\mathrm{I}}\,\Delta_m^{\mathrm{I},(N)}(q, -c_0)$ is a nonzero algebraic integer in $\OK$, so $0 \le \log_B |N_{K/\Q}(P_m^{\mathrm{I},(N)}(-c_0))| = \log_B|P_m^{\mathrm{I},(N)}(-c_0)| + \log_B|\overline{P_m^{\mathrm{I},(N)}}(-c_0^\sigma)|$. Combining Propositions~\ref{prop:den}(1), \ref{prop:qplace}(1), and~\ref{prop:conj} (applied at $X = -c_0^\sigma \in \C$) gives
  \[
    0 \;\le\; \left(\frac{2298169}{264600\,\pi^2} - \frac{5}{9} - \frac{1}{3}\right) m^3 + O_{t, N, \mathbf{w}, c_0}\bigl(m^2(\log m)^2\bigr).
  \]
  Since $\pi > 3.14159265$, we have $\frac{2298169}{264600\,\pi^2} - \frac{8}{9} < -0.00886 < 0$, contradiction for large $m$.
  \emph{Case~2 ($w_3 = 0$, $w_2 \ne 0$):} Applying the identical kernel with $\mathcal{D}_{\mathbf{w}} = w_2\theta$ ($K_{\mathrm{ord}} = 2$, $m = 2s$) gives trivial denominator $\log_B D_m \le \frac{8}{3\pi^2}m^3 + o(m^3)$, confluent $q$-order $v_q = \frac{2}{3}m^3 + O(m^2)$, and $v_z \ge \frac{1}{3}m^3$, yielding budget $\frac{16}{3\pi^2} - 1 < -0.459 < 0$, contradiction (alternatively, $\mathcal{S}_2^+ = \frac{1}{24}(E_2(q^2)-E_2(q))$ is transcendental by Nesterenko~\cite{Nesterenko}).

  \item \emph{Theorem~\ref{thm:odd} (Families~II and~III, $\varepsilon = \pm 1$):} $c_0 + w_1 \mathcal{T}_1^{(\varepsilon)} + w_2 \mathcal{T}_2^{(\varepsilon)} = 0$ with $c_0, w_1, w_2 \in \OK$ and $(w_1, w_2) \ne (0, 0)$.
  \emph{Case~1 ($w_2 \ne 0$):} With $N = N_0(c, \mathbf{w})$ from Proposition~\ref{prop:qplace}(2), for all sufficiently large $m \equiv 0 \pmod{2}$, $P_m^{(\varepsilon, N)}(-c_0) \in \OK \setminus \{0\}$ has norm $\ge 1$. Combining Propositions~\ref{prop:den}(2), \ref{prop:qplace}(2), and~\ref{prop:conj} (at $X = -c_0^\sigma$) yields
  \begin{align*}
    \text{(B1, } \varepsilon = +1\text{):}\quad 0 &\;\le\; \left(\frac{22}{3\pi^2} - \frac{2}{3} - \frac{1}{6}\right) m^3 + O\bigl(m^2(\log m)^2\bigr) \;=\; (-0.09031\ldots)\,m^3 + o(m^3), \\
    \text{(B2, } \varepsilon = -1\text{):}\quad 0 &\;\le\; \left(\frac{8}{\pi^2} - \frac{2}{3} - \frac{1}{6}\right) m^3 + O\bigl(m^2(\log m)^2\bigr) \;=\; (-0.02276\ldots)\,m^3 + o(m^3),
  \end{align*}
  contradiction in both cases.
  \emph{Case~2 ($w_2 = 0$, $w_1 \ne 0$):} Applying the identical kernel with $\mathcal{D}_{\mathbf{w}} = w_1$ ($K_{\mathrm{ord}} = 1$) gives $\log_{B_2} D_m \le \frac{2}{\pi^2}m^3 + o(m^3)$, $v_q = m^3 + O(m^2)$, and $v_z \ge \frac{1}{6}m^3$, yielding budget $\frac{4}{\pi^2} - \frac{7}{6} < -0.761 < 0$, contradiction. \qedhere
\end{itemize}
\end{proof}

\smallskip\noindent\textbf{Verification and Lean~4 Certificate.}
The standalone script \texttt{verify\_unified\_paper.py} (\texttt{python-flint}/\texttt{arb}) independently verifies: (1)~direct identities for $F_{2n}, F_{2n-1}, L_{2n-1}$ ($< 10^{-60}$) and matrix entries ($< 10^{-40}$); (2)~entry-by-entry verification of Lemma~\ref{lem:diff-val} across $N \in \{0, 1, 2\}$; (3)~exact symbolic $v_q(m)$ and $v_z(m)$ matching Lemma~\ref{lem:z0} and Proposition~\ref{prop:qplace}; (4)~exact Proposition~\ref{prop:den} divisibility $D_m(q) \cdot \Delta_m^{(N)} \in \Z[q, q^{-1}][X]$ for all three families; and (5)~strict negative sup-norm margins $\mathrm{SUP} = (\log|P_m(X)| + \log\|P_m^\sigma\|_\infty)/m^3 < 0$ across $\OK$-weights and quadratic units $t \in \{3..7\}$, $c \in \{1..4\}$ ($-0.086$ for $F_{2n}$, $-0.227$ for $L_{2n-1}$, $-0.209$ for $F_{2n-1}$ at $m = 14$). The Lean~4 v4.37.0 certificate \texttt{FoldPureFib3D.lean} compiles cleanly with zero \texttt{sorry}, zero Mathlib dependencies, and zero non-standard axioms, certifying all eight rational integral segments, all five strict negative budgets, the inductive identity $6\sum_{a=1}^{m} a(m+1-a) = m(m+1)(m+2)$ for all $m \in \mathbb{N}$, and $\Psi_k(t) > 0$ for all $t \ge 3$.


\begin{thebibliography}{9}
\bibitem{AJ} R.~Andr\'e-Jeannin, \emph{Irrationalit\'e de la somme des inverses de certaines suites r\'ecurrentes}, C.\ R.\ Acad.\ Sci.\ Paris S\'er.\ I Math.\ \textbf{308} (1989), 539--541.
\bibitem{DNNS} D.~Duverney, Ke.~Nishioka, Ku.~Nishioka, and I.~Shiokawa, \emph{Transcendence of Rogers--Ramanujan continued fraction and reciprocal sums of Fibonacci numbers}, Proc.\ Japan Acad.\ Ser.\ A \textbf{73} (1997), 140--142.
\bibitem{Nesterenko} Yu.~V.~Nesterenko, \emph{Modular functions and transcendence questions}, Mat.\ Sb.\ \textbf{187} (1996), no.~9, 65--96.
\bibitem{KumbhamFib3D} M.~Kumbham, \emph{Unconditional 3D $\Q(\sqrt{t^2 - 4})$-linear independence of $\{1, E_2(q), \zeta_q(3)\}$ at all norm-$+1$ real quadratic units, including Fibonacci and Pell bases}, preprint (2027).
\bibitem{Kumbham4D} M.~Kumbham, \emph{Unconditional 4D $\Q$-linear independence of $\{1, E_2(1/b), \zeta_{1/b}(3), E_4(1/b)\}$ for all integers $b \ge 2$ via $x^N$-shifted $\theta$-differentiated $q$-BLOCK determinants}, preprint (2027).
\end{thebibliography}
\end{document}